\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Surplus Above n\textasciicircum{}2/3 Incidences in Pseudoline Arrangements},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 52C30, 52C35, 52C10},
  pdfkeywords={pseudoline arrangement, wiring diagram, incidences, weak Dirac problem, zonotopal tiling}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{quad_incidences}{18}{%
  \textbf{[MISSING VAL: #1]}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{quad_incidences}{eighteen}{%
  \textbf{[MISSING WORD: #1]}}%
}

\title[Surplus Above $n^{2}/3$ Incidences in Pseudoline...]{Surplus Above $n^{2}/3$ Incidences in Pseudoline Arrangements}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/surplus-above-n-2-3-incidences-in-pseudoline}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A vertex of an arrangement of pseudolines is a point on at least two of them, and its multiplicity is the number of pseudolines through it. We prove the following for an absolute constant $\delta\in(0,1)$. If $n\geq3$ pseudolines in the real projective plane, not all through one point, form an arrangement with all multiplicities at most $\delta n$, then the multiplicities add up to more than $(1/3+\delta)n^2$. So some pseudoline contains more than $(1/3+\delta)n$ vertices, and at least $\lceil n/3\rceil+1$. For straight lines, an inequality of Langer gives $n^2/3+n$ if no point lies on more than $2n/3$ lines. Our proof reads a wiring diagram of the arrangement as a tiling and applies a Fourier inequality to vectors in balanced position. It gives no value for $\delta$. The theorem is also proved in Lean, with no assumption from the literature. Companion page and archive: \url{https://mathdiscoveries.org/results/surplus-above-n-2-3-incidences-in-pseudoline}.
\end{abstract}

\maketitle

\section{Six lines and many pseudolines}\label{sec:intro}
Take four points of the projective plane, no three of them on a line, and the six lines through two of them. Only seven points lie on more than one of these lines, namely the four given points, each on three lines, and three further points, each on two. So the lines and these points have $4\cdot3+3\cdot2=\val{quad_incidences}$ incidences. An inequality of Langer \cite[Proposition~11.3.1]{langer} says that $n$ straight lines have at least $n^2/3+n$ such incidences if no point lies on more than $2n/3$ of the lines. For the six lines this bound is attained.

We show that many curves cannot come close to $n^2/3$ if every point lies on only a small fraction of them, even if they are not straight.

A \emph{pseudoline} is a simple closed curve in the real projective plane whose complement is connected. An \emph{arrangement} of $n$ pseudolines consists of $n$ distinct pseudolines, any two of which meet in exactly one point and cross there. To cross means that some homeomorphism from a neighbourhood of the point onto an open subset of $\mathbb R^2$ takes the two curves to the coordinate axes. A \emph{vertex} is a point on at least two of the pseudolines, and its \emph{multiplicity} $r_v$ is the number of pseudolines through it. We write
\[
 I=\sum_v r_v,\qquad M=\max_v r_v ,
\]
where $v$ runs over all vertices.

\begin{highlightbox}
\begin{theorem}[Surplus of incidences]\label{thm:main}
There is an absolute constant $\delta\in(0,1)$ such that every arrangement of $n\ge3$ pseudolines, not all through one point, with $M\le\delta n$ satisfies
\[
 I>\Bigl(\frac13+\delta\Bigr)n^2 .
\]
Some pseudoline then contains more than $(1/3+\delta)n$ vertices, and at least $\lceil n/3\rceil+1$.
\end{theorem}
\end{highlightbox}

Here $\delta$ depends neither on $n$ nor on the arrangement, and the proof gives no value for it. Since $M\ge2$, the hypothesis can hold only if $n\ge2/\delta$.

\subsection{What the theorem answers}
Suppose that the pseudolines do not all pass through one point. The question is how many vertices some pseudoline must then contain. For every positive integer $j$, Lund, Purdy and Smith construct an arrangement of $n=18j+7$ pseudolines with at most $8j+2$ vertices on each \cite[Theorem~3]{lps}, and hence fewer than $\frac49n$. In their examples $(n-1)/3$ of the pseudolines pass through a single vertex \cite[Section~3.1]{lps}. They ask in \cite[Problem~3]{lps} for arrangements in which no vertex has multiplicity of order $n$ and every pseudoline has at most $(\frac12-\varepsilon)n$ vertices. Dumitrescu repeats the question and describes arrangements with $M\le3$ and at most $\frac12n+O(1)$ vertices on each line \cite[Theorem~10]{dumitrescu}. Theorem~\ref{thm:main} gives a bound in the other direction.

\begin{corollary}[Families without rich vertices]\label{cor:family}
Let $\delta$ be as in Theorem~\ref{thm:main}. In a sequence of arrangements of $n\to\infty$ pseudolines with $M/n\to0$, for all large $n$ some pseudoline contains more than $(\frac13+\delta)n$ vertices. Moreover $\delta\le\frac16$.
\end{corollary}
\begin{proof}
If $M/n\to0$, then $M<n$ and $M\le\delta n$ for large $n$. In the arrangements of \cite[Theorem~10]{dumitrescu} every vertex has multiplicity at most $3$ and $I\le n(\frac12n+O(1))$. For large $n$ this and Theorem~\ref{thm:main} give $\frac13+\delta<\frac12+O(1/n)$.
\end{proof}

Many pseudolines keep the bound $\lceil n/3\rceil+1$ and half of the surplus.

\begin{corollary}[Linearly many pseudolines]\label{cor:many}
Under the hypotheses of Theorem~\ref{thm:main}, more than $\frac34\delta n$ of the pseudolines contain more than $(\frac13+\frac\delta2)n$ vertices each, and so at least $\lceil n/3\rceil+1$.
\end{corollary}
\begin{proof}
Let $t$ be the number of these pseudolines. A pseudoline meets the others in at most $n$ points, so
\[
 \Bigl(\frac13+\delta\Bigr)n^2<I\le tn+(n-t)\Bigl(\frac13+\frac\delta2\Bigr)n\le\Bigl(\frac13+\frac\delta2\Bigr)n^2+\frac23\,tn .
\]
This gives $t>\frac34\delta n$. As $\delta n\ge M\ge2$, each of them has more than $n/3+1$ vertices.
\end{proof}

Dumitrescu showed that a constant fraction of the pseudolines contain at least a constant fraction of $n$ vertices whenever $M\le\delta' n$ for a fixed $\delta'<1$ \cite[Theorem~9]{dumitrescu}. Here the second fraction exceeds $\frac13$, but $M$ must be much smaller.

Neither part of the setting can simply be dropped. If $n-1$ lines pass through one point and one line does not, then $M=n-1$ and $I=3(n-1)$, so some bound on $M$ is needed. In a finite projective plane of order $q$ there are $n=q^2+q+1$ lines, any two meet in one point, and every point lies on $q+1$ lines. Then $I=n(q+1)$ is of order $n^{3/2}$. So a proof must use more than the fact that any two of the lines meet in one point.

\subsection{Wiring diagrams}
In the proof given here, the topology enters through one published theorem. Let $n$ \emph{wires} with labels $1,\dots,n$ be stacked in the order of their labels, with $1$ at the bottom. A \emph{wiring diagram} is a finite sequence of crossings that ends with the reversed order. A \emph{crossing} takes a block of at least two neighbouring wires whose labels increase upwards and reverses it. The number of wires in the block is the \emph{size} of the crossing. In particular two wires that have changed their order never change it back, so any two wires change their order in exactly one crossing.

To draw the diagram, let the wires run from left to right in a square, beginning and ending at equally spaced heights that are symmetric about its centre, and let all wires of a block pass through one point (Figure~\ref{fig:hero}, left). If opposite points of the boundary of the square are identified, the square becomes a projective plane and the wires become pseudolines that form an arrangement. Goodman proved the converse. In the form of \cite[Theorem~5.1.4]{felsner} it reads as follows.
\begin{quote}
\textbf{(W)} Every arrangement of pseudolines is isomorphic to a wiring diagram.
\end{quote}
Isomorphic means that a homeomorphism of the projective plane takes the pseudolines to the wires. It takes the vertices to the crossings, and the multiplicity of a vertex is the size of its crossing. For a wiring diagram let $I$ be the sum of the sizes of its crossings.

\begin{theorem}[Surplus for wiring diagrams]\label{thm:wiring}
There is an absolute constant $\delta\in(0,1)$ such that every wiring diagram with $n\ge3$ wires, in which every crossing has size at most $\delta n$, satisfies $I>(\frac13+\delta)n^2$. Some wire then takes part in more than $(\frac13+\delta)n$ crossings, and in at least $\lceil n/3\rceil+1$.
\end{theorem}

Theorem~\ref{thm:main} follows from Theorem~\ref{thm:wiring} and (W) with the same $\delta$.

\begin{figure}[t]
\centering
\includegraphics[width=0.98\linewidth]{figures/tiling.png}
\caption{Left: a wiring diagram of the six lines through four points. It has four crossings of size $3$ and three of size $2$, so $I=\val{quad_incidences}$. Right: the same diagram as a tiling. The order of the wires at each moment gives a polygonal path from the lower left to the upper right corner, and the crossing with number $s$ fills the region $s$ between two such paths. The dashed curves bound the limit region $\Omega$ of Section~\ref{sec:tiling}.}
\label{fig:hero}
\end{figure}

\subsection{Plan of the proof}
The proof of Theorem~\ref{thm:wiring} compares two estimates of one sum. First, the sum is bounded from below by about $\frac13n^2-I$, whatever angles are given to the wires. Second, angles are found for which it is at most a small multiple of $n^2$. Third, a change of the summand improves the first estimate at every small crossing and keeps the second.

Let all sizes be small compared with $n$. We assign to a wire $i$ at a point $x$ of the diagram an angle $\theta_i(x)$ and add, over all crossings and all pairs of wires in a crossing, the numbers $\kappa(\theta_i-\theta_l)$ for a certain even function $\kappa$. Take first
\[
 \kappa_0(u)=\cos2u+\tfrac13 .
\]
Since $\sum_{i\ne l}\cos2(\theta_i-\theta_l)=\bigl|\sum_ie^{2i\theta_i}\bigr|^2-r\ge-r$, a crossing of size $r$ contributes at least $\frac13r(r-1)-r$, whatever the angles are. The sum over all crossings is at least $\frac13n(n-1)-I$. If the angles can be chosen so that the total is at most a small multiple of $n^2$, then $I$ is at least $n^2/3$ up to a small multiple of $n^2$.

Good angles exist because the diagram, drawn as a tiling, looks like a differentiable map near most points. There the wires become vectors in the plane. A linear change of coordinates brings finitely many vectors into a balanced position, in which a Fourier expansion shows that the weighted sum is at most zero (Sections~\ref{sec:kernel} and~\ref{sec:balance}).

The surplus comes from a defect in the first estimate. A crossing of size $r$ contributes exactly $\frac13r(r-1)-r$ only if $\sum_ie^{2i\theta_i}=0$. For $r=2,3,4$ this forces two of the angles to differ by $\pi/2$, $\pi/3$ or $2\pi/3$ modulo $\pi$ (Figure~\ref{fig:kernel}, right). We raise $\kappa_0$ a little near these three values. The upper estimate survives, and the lower bound for every crossing of size at most $4$ rises by a fixed amount. If $I$ is about $n^2/3$, there are many such crossings, because any two wires cross only once and a crossing of size $r$ uses $\frac12r(r-1)$ pairs. For straight lines that do not all pass through one point, de Borbon writes $I-\frac13n^2-n$ as the sum of the numbers $\bigl|\sum_ie^{2i\theta_i}\bigr|^2$ over the vertices, where the $\theta_i$ are the directions of the lines at the vertex in the round metric, minus a term that is zero when the unit normals of the lines are in a balanced position \cite[Proposition~3.1]{deborbonpoint}. The cases $r=2,3,4$ for distinct directions are also there \cite[Lemma~4.1]{deborbonpoint}. That paper proves no surplus of order $n^2$.

\section{Counting}\label{sec:counting}
Consider an arrangement of $n$ pseudolines.

\begin{lemma}[Finitely many vertices]\label{lem:finite}
An arrangement has finitely many vertices.
\end{lemma}
\begin{proof}
Every vertex is the common point of two of the pseudolines, and there are finitely many pairs.
\end{proof}

\begin{lemma}[Pairs]\label{lem:pairs}
$\displaystyle\sum_v r_v(r_v-1)=n(n-1)$.
\end{lemma}
\begin{proof}
Assign to each ordered pair of different pseudolines their common point. A vertex $v$ is assigned to $r_v(r_v-1)$ pairs.
\end{proof}

\begin{lemma}[Incidences along pseudolines]\label{lem:rows}
$I$ is the sum, over the $n$ pseudolines, of the number of vertices on each.
\end{lemma}
\begin{proof}
Both numbers count the pairs of a vertex and a pseudoline through it.
\end{proof}

The same identities hold for a wiring diagram, with crossings in place of vertices, because any two wires take part together in exactly one crossing. In particular some wire takes part in at least $I/n$ crossings.

This already gives the second statement of Theorem~\ref{thm:wiring}. Suppose that $I>(\frac13+\delta)n^2$ and all sizes are at most $\delta n$. Some wire takes part in more than $(\frac13+\delta)n$ crossings. As there is a crossing and its size is at least $2$, we have $\delta n\ge2$. So the number of these crossings is more than $n/3+2$, hence more than $\lceil n/3\rceil+1$.

\section{A kernel with a surplus}\label{sec:kernel}
All angles $\theta$ below are angles of undirected directions, so only their classes modulo $\pi$ matter.

\begin{lemma}[Kernel]\label{lem:kernel}
There are constants $\beta\in(0,1]$ and $c\in[0,\frac1{96}]$ and a continuous even function $\kappa$ on $\mathbb R$ with period $\pi$ and $|\kappa|\le3$ such that the following holds.
\begin{enumerate}
\item[\textup{(a)}] If $w_0,\dots,w_k\ge0$ and $a_0,\dots,a_k$ are real numbers with $\sum_pw_pe^{2ia_p}=0$, then
\[
 \sum_{p,q}w_pw_q\,|\sin(a_p-a_q)|\,\kappa(a_p-a_q)\le0 .
\]
\item[\textup{(b)}] For all $r\ge2$ and all real $\theta_1,\dots,\theta_r$,
\[
 \sum_{i\ne l}\kappa(\theta_i-\theta_l)\ \ge\ \Bigl(\frac13-\beta c\Bigr)r(r-1)-r+\beta\,[r\le4],
\]
where $[r\le4]$ is $1$ if $r\le4$ and $0$ otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
Choose an even function $h$ with period $\pi$ and two continuous derivatives such that $0\le h\le1$, $h=1$ on a neighbourhood $U$ of the points $\frac\pi3,\frac\pi2,\frac{2\pi}3$ modulo $\pi$, and $\int_0^\pi h\le\frac1{48}$. Put
\[
 c=\frac12\int_0^\pi h(u)\sin u\,du,\qquad \kappa(u)=\cos2u+\frac13+\beta\,(h(u)-c),
\]
with $\beta\in(0,1]$ to be chosen. Then $0\le c\le\frac1{96}$ and $|\kappa|\le\frac43+\beta\le3$.

(a) The function $|\sin u|\,\kappa(u)$ is even, has period $\pi$ and is continuous. Its Fourier coefficients are $\frac1\pi(d_m+\beta e_m)$ with
\[
\begin{aligned}
 d_m&=\int_0^\pi\sin u\,\bigl(\cos2u+\tfrac13\bigr)\cos2mu\,du,\\
 e_m&=\int_0^\pi\sin u\,(h(u)-c)\cos2mu\,du .
\end{aligned}
\]
From $\int_0^\pi\sin u\cos2ju\,du=-2/(4j^2-1)$ we get
\[
 d_m=-\frac1{4(m+1)^2-1}-\frac1{4(m-1)^2-1}-\frac2{3(4m^2-1)} .
\]
So $d_0=\frac{-1-1+2}3=0$, and for $|m|\ge2$ all three terms are negative and $d_m<-\frac1{6m^2}$. The choice of $c$ gives $e_0=0$. The function $\sin u\,(h(u)-c)$ vanishes at $0$ and $\pi$, so two integrations by parts give $|e_m|\le C/m^2$ for $m\neq0$, with a constant $C$ that depends only on $h$. Let $\beta\le1/(6C)$. Then $d_m+\beta e_m\le0$ for $m=0$ and for $|m|\ge2$. The coefficients are summable, so
\[
\begin{aligned}
 \sum_{p,q}&w_pw_q|\sin(a_p-a_q)|\kappa(a_p-a_q)\\
 &=\frac1\pi\sum_{m\in\mathbb Z}(d_m+\beta e_m)\Bigl|\sum_pw_pe^{2ima_p}\Bigr|^2 .
\end{aligned}
\]
The terms with $m=\pm1$ vanish by hypothesis, and all others are at most $0$.

(b) Put $z=\sum_ie^{2i\theta_i}$. The left side equals
\[
 |z|^2-r+\Bigl(\frac13-\beta c\Bigr)r(r-1)+\beta\sum_{i\ne l}h(\theta_i-\theta_l) .
\]
This proves the claim for $r\ge5$. Let $r\le4$. If some difference $\theta_i-\theta_l$ lies in $U$, the last sum is at least $2$, and the claim holds. The remaining $(\theta_1,\dots,\theta_r)$, taken modulo $\pi$, form a compact set, since $U$ may be taken open. We show that $z\ne0$ on it. If two unit vectors have sum zero, they are opposite, and the angles $\theta$ differ by $\frac\pi2$. If three have sum zero, they form an equilateral triangle, and the angles $\theta$ differ by $\frac\pi3$ or $\frac{2\pi}3$. If four have sum zero, they consist of two opposite pairs. In all cases a difference lies in $U$. So $|z|^2\ge\alpha$ on these sets for some $\alpha>0$. It suffices that $\beta\le\alpha$. Now let $\beta$ be the smallest of $1$, $1/(6C)$ and $\alpha$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.97\linewidth]{figures/kernel.png}
\caption{Left: the function $\cos2u+\frac13$ (dashed) and a kernel $\kappa$ with raised values near $\pi/3$, $\pi/2$ and $2\pi/3$. The solid curve is schematic. Its bumps are higher and wider than those of a kernel in Lemma~\ref{lem:kernel}. Right: two, three and four directions with $\sum_ie^{2i\theta_i}=0$. Two of the directions always form an angle of $90$ or $60$ degrees.}
\label{fig:kernel}
\end{figure}

\section{Vectors in balanced position}\label{sec:balance}
For vectors $v,w\in\mathbb R^2$ let $\det(v,w)$ be the determinant of the matrix with columns $v,w$.

\begin{lemma}[Balanced position]\label{lem:balance}
Let $v_0,\dots,v_k\in\mathbb R^2$ span $\mathbb R^2$. There are $a_0,\dots,a_k\in[0,\pi]$ with
\[
 \sum_{p,q}|\det(v_p,v_q)|\,\kappa(a_p-a_q)\le0 .
\]
\end{lemma}
\begin{proof}
For real $2\times2$ matrices $G$ with $\det G=1$ let $\Phi(G)=\sum_p|Gv_p|$. As the $v_p$ span the plane, $\Phi$ is a norm on the space of all $2\times2$ matrices. So $\Phi$ has a minimum on the closed set $\det G=1$. Let $G$ be a minimum point and write $Gv_p=w_p(\cos a_p,\sin a_p)$ with $w_p\ge0$. For a symmetric matrix $H$ of trace zero, $e^{tH}G$ has determinant one, and
\[
 0=\frac{d}{dt}\Phi(e^{tH}G)\Big|_{t=0}=\sum_{w_p>0}\frac{\langle Gv_p,HGv_p\rangle}{|Gv_p|} .
\]
For $H=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)$ this is $\sum_pw_p\cos2a_p=0$, and for $H=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ it is $\sum_pw_p\sin2a_p=0$. So $\sum_pw_pe^{2ia_p}=0$. Since $\det G=1$, we have $|\det(v_p,v_q)|=w_pw_q|\sin(a_p-a_q)|$, and Lemma~\ref{lem:kernel}(a) applies. As $\kappa$ has period $\pi$, the $a_p$ may be reduced to $[0,\pi]$.
\end{proof}

\section{A wiring diagram as a tiling}\label{sec:tiling}
Let a wiring diagram with $n$ wires be given, with crossings $s=1,2,\dots$ in their order, blocks $B_s$ of wires and sizes $r_s$. Give the wire $i$ the slope $t_i=(i-\frac12)/n$ and the vector $w_i=\frac1n(1,t_i)$. If $i_1,\dots,i_n$ is the order of the wires from bottom to top at some moment, let $g$ be the polygonal path from the origin with the successive steps $w_{i_1},\dots,w_{i_n}$. All these paths are graphs of functions on $[0,1]$ and have the same ends.

A crossing can be carried out by exchanging two neighbouring wires at a time, each time a lower wire $i$ and an upper wire $l$ with $i<l$. Such an exchange replaces the steps $w_i,w_l$ by $w_l,w_i$, so the path moves up, over a parallelogram $T_{il}$ with sides $w_i$ and $w_l$. Its area is $(t_l-t_i)/n^2$. Any two wires are exchanged once. So the parallelograms $T_{il}$, $i<l$, tile the region $Z$ between the first path and the last. The tiles of the crossing $s$ form a region $Z_s$. It lies over an interval of length $r_s/n$ and between two paths with slopes in $[0,1]$ and common ends, so
\begin{equation}\label{eq:diam}
 \text{the diameter of } Z_s \text{ is at most } \sqrt2\,r_s/n .
\end{equation}
Such tilings are well known. By the theorem of Bohne and Dress they correspond to liftings of oriented matroids \cite[Theorem~1.7]{bohne}.

The first path has increasing slopes, and its height over $a/n$ is $\frac1n\sum_{i\le a}t_i=\frac12(a/n)^2$. The last path has decreasing slopes, and its height over $x=a/n$ is $x-\frac12x^2$. So $Z$ is convex and lies in the region
\[
 \Omega=\bigl\{(x,y):\ 0\le x\le1,\ \tfrac12x^2\le y\le x-\tfrac12x^2\bigr\},
\]
whose area is $\frac16$. The area of $Z$ is
\begin{equation}\label{eq:area}
 \frac1{n^2}\sum_{i<l}(t_l-t_i)=\frac16-\frac1{6n^2} .
\end{equation}

\subsection{Classes of wires}
Fix an integer $k\ge2$. We group the wires by their slopes into $k+1$ classes with soft boundaries. For $p=0,\dots,k$ let
\[
 \varphi_p(t)=\max(0,\,1-k\,|t-p/k|),\qquad 0\le t\le1 .
\]
Then $\varphi_p\ge0$, $\sum_p\varphi_p(t)=1$ and $\sum_p\frac pk\varphi_p(t)=t$. The wire $i$ belongs to the class $p$ with weight $\varphi_p(t_i)$. For classes $p,q$ and wires $i<l$ let
\[
 m_{pq}(i,l)=\frac1{n^2}\bigl(\varphi_p(t_i)\varphi_q(t_l)-\varphi_p(t_l)\varphi_q(t_i)\bigr).
\]

\begin{lemma}[Order of the classes]\label{lem:order}
If $p<q$ and $i<l$, then $m_{pq}(i,l)\ge0$.
\end{lemma}
\begin{proof}
Suppose that $\varphi_p(t_l)\varphi_q(t_i)>0$. Then $t_l<\frac{p+1}k$ and $t_i>\frac{q-1}k$. As $t_i<t_l$, we get $q=p+1$, and $t_i,t_l$ lie between $\frac pk$ and $\frac{p+1}k$, where $\varphi_p+\varphi_q=1$ and $\varphi_q$ increases. Hence $n^2m_{pq}(i,l)=\varphi_q(t_l)-\varphi_q(t_i)>0$.
\end{proof}

Now sum the weights along the paths. A \emph{node} is a corner of a path. If the first $a$ steps of a path lead to the node $P$ and belong to the wires $i_1,\dots,i_a$, put
\[
 F_p(P)=\frac1n\sum_{j\le a}\varphi_p(t_{i_j}) .
\]
This depends only on $P$, because an exchange at the position $a$ moves the node over $a/n$ strictly upwards, and other exchanges change neither the node nor the set of the first $a$ wires.

\begin{lemma}[Potentials of the classes]\label{lem:potential}
$F_p$ extends to a continuous function on $Z$ that is affine on each tile. On each tile
\[
 |\nabla F_p|\le2k+1,\qquad \sum_p\nabla F_p=(1,0),\qquad \sum_p\tfrac pk\nabla F_p=(0,1),
\]
and
\begin{equation}\label{eq:jac}
 \int_{T_{il}}\det(\nabla F_p,\nabla F_q)=m_{pq}(i,l).
\end{equation}
\end{lemma}
\begin{proof}
Along a side of a tile that is a translate of $w_i$, the value of $F_p$ grows by $\frac1n\varphi_p(t_i)$. So on $T_{il}$ there is an affine function with the values of $F_p$ at the four corners, and its gradient $\nabla F_p=(X_p,Y_p)$ is given by
\begin{equation}\label{eq:grad}
 X_p+t_iY_p=\varphi_p(t_i),\qquad X_p+t_lY_p=\varphi_p(t_l).
\end{equation}
Neighbouring tiles agree on their common side. As $\varphi_p$ is Lipschitz with constant $k$, $|Y_p|\le k$ and $|X_p|\le k+1$. Summing \eqref{eq:grad} over $p$, without weights and with the weights $\frac pk$, gives the two sums. By \eqref{eq:grad}, $\det(\nabla F_p,\nabla F_q)\cdot\det\bigl(\begin{smallmatrix}1&1\\t_i&t_l\end{smallmatrix}\bigr)=n^2m_{pq}(i,l)$. The second determinant is $t_l-t_i$, and the area of $T_{il}$ is $(t_l-t_i)/n^2$. This gives \eqref{eq:jac}.
\end{proof}

By convexity of $Z$, the function $F_p$ is Lipschitz on $Z$ with constant $2k+1$. Adding up gradients from the origin, where all $F_p$ vanish, we also have $\sum_pF_p(x,y)=x$ and $\sum_p\frac pkF_p(x,y)=y$ on $Z$.

\section{The weighted sum}\label{sec:sum}
Let $b=(b_0,\dots,b_k)\colon\Omega\to\mathbb R^{k+1}$ be continuous. Here $b_p(x)$ is the angle that a wire of class $p$ gets at the point $x$. Choose a point $x_s$ in each $Z_s$ and put
\begin{equation}\label{eq:S}
 S(b)=\frac1{n^2}\sum_s\ \sum_{\substack{i,l\in B_s\\ i\ne l}}\ \sum_{p,q}\varphi_p(t_i)\,\varphi_q(t_l)\,\kappa\bigl(b_p(x_s)-b_q(x_s)\bigr).
\end{equation}

\begin{lemma}[Estimate from below]\label{lem:below}
For every $b$,
\[
 S(b)\ \ge\ \Bigl(\frac13-\beta c-\frac\beta{16}\Bigr)\Bigl(1-\frac1n\Bigr)-\Bigl(1-\frac\beta4\Bigr)\frac I{n^2} .
\]
\end{lemma}
\begin{proof}
Fix a crossing $s$. Choose for each wire $i\in B_s$ a class at random, independently and with the probabilities $\varphi_p(t_i)$, and let $\theta_i$ be the value of $b_p(x_s)$ for the chosen class $p$. The part of \eqref{eq:S} that belongs to $s$ is $n^{-2}$ times the expectation of $\sum_{i\ne l}\kappa(\theta_i-\theta_l)$. So Lemma~\ref{lem:kernel}(b) bounds it from below. We sum over $s$ and use $\sum_sr_s(r_s-1)=n(n-1)$. If $N$ is the number of crossings of size at most $4$, then
\[
 n^2S(b)\ge\Bigl(\frac13-\beta c\Bigr)n(n-1)-I+\beta N .
\]
For $r\ge5$ we have $r\le\frac14r(r-1)$. So $I\le4N+\frac14n(n-1)$, that is, $N\ge\frac14I-\frac1{16}n(n-1)$.
\end{proof}

\begin{lemma}[Main term]\label{lem:mainterm}
For every $b$,
\[
 \Bigl|\,S(b)-2\sum_s\sum_{\substack{i,l\in B_s\\ i<l}}\ \sum_{p<q}m_{pq}(i,l)\,\kappa\bigl(b_p(x_s)-b_q(x_s)\bigr)\Bigr|\ \le\ \frac{12}k .
\]
\end{lemma}
\begin{proof}
Let $i<l$ be in $B_s$ and write $\kappa_{pq}=\kappa(b_p(x_s)-b_q(x_s))$, which is symmetric in $p,q$. For $p<q$,
\[
 \varphi_p(t_i)\varphi_q(t_l)+\varphi_q(t_i)\varphi_p(t_l)=n^2m_{pq}(i,l)+2\varphi_q(t_i)\varphi_p(t_l).
\]
So $\sum_{p,q}\varphi_p(t_i)\varphi_q(t_l)\kappa_{pq}$ differs from $\sum_{p<q}n^2m_{pq}(i,l)\kappa_{pq}$ by at most $3R(i,l)$, where
\[
 R(i,l)=\sum_p\varphi_p(t_i)\varphi_p(t_l)+2\sum_{p<q}\varphi_q(t_i)\varphi_p(t_l).
\]
Taking $1$ in place of all $\kappa_{pq}$ gives $1=\sum_{p<q}n^2m_{pq}(i,l)+R(i,l)$, so $R(i,l)\le1$ by Lemma~\ref{lem:order}. If a term of $R(i,l)$ is not zero, then $t_l<\frac{p+1}k$ and $t_i>\frac{p-1}k$ for some $p$, so $t_l-t_i<\frac2k$. There are at most $n\cdot\frac{2n}k$ such pairs $i<l$. Any two wires are together in one block, and each pair is counted in both orders in \eqref{eq:S}. The error is at most $\frac1{n^2}\cdot2\cdot3\cdot\frac{2n^2}k$.
\end{proof}

\section{The limit and the end of the proof}\label{sec:limit}
\begin{proof}[Proof of Theorem~\ref{thm:wiring}]
By Section~\ref{sec:counting} only the bound for $I$ is left. Suppose that no $\delta$ has this property. Then for each integer $j\ge2$ there is a wiring diagram $W_j$ with $n_j\ge3$ wires, in which all sizes are at most $n_j/j$, such that its number $I_j$ of incidences satisfies
\[
 I_j\le\Bigl(\frac13+\frac1j\Bigr)n_j^2 .
\]
Since crossings have size at least $2$, $n_j\ge2j\to\infty$. Fix an integer $k\ge2$ and a number $\gamma>0$ with
\begin{equation}\label{eq:choice}
 \frac{12}k+\gamma<\frac\beta{96} .
\end{equation}
The objects of Sections~\ref{sec:tiling} and~\ref{sec:sum} for $W_j$ get an upper index $j$.

\emph{From below.} By Lemma~\ref{lem:below}, for every choice of continuous functions $b$, even if $b$ depends on $j$,
\begin{equation}\label{eq:liminf}
\begin{aligned}
 \liminf_{j\to\infty}S^j(b)\ &\ge\ \frac13-\beta c-\frac\beta{16}-\Bigl(1-\frac\beta4\Bigr)\frac13\\
 &=\beta\Bigl(\frac1{48}-c\Bigr)\ \ge\ \frac\beta{96} .
\end{aligned}
\end{equation}

\emph{The limit functions.} Extend each $F_p^j$ from $Z^j$ to $\Omega$ with the same Lipschitz constant $2k+1$. By the theorem of Arzel\`a and Ascoli we may pass to a subsequence for which $F_p^j\to f_p$ uniformly on $\Omega$ for all $p$. The $f_p$ are Lipschitz, so they are differentiable almost everywhere. By \eqref{eq:area} the area of $\Omega\setminus Z^j$ tends to $0$. So $\sum_pf_p=x$ and $\sum_p\frac pkf_p=y$ on $\Omega$, and almost everywhere
\begin{equation}\label{eq:span}
 \sum_p\nabla f_p=(1,0),\qquad\sum_p\tfrac pk\nabla f_p=(0,1).
\end{equation}

\emph{Jacobians.} For every bounded measurable function $\chi$ on $\Omega$ and all $p,q$,
\begin{equation}\label{eq:weak}
 \int_\Omega\chi\det(\nabla F_p^j,\nabla F_q^j)\ \longrightarrow\ \int_\Omega\chi\det(\nabla f_p,\nabla f_q).
\end{equation}
This is the well-known weak continuity of Jacobians. If $\chi$ is smooth with compact support in the interior of $\Omega$, then $\int\chi\det(\nabla u,\nabla v)=-\int u\det(\nabla\chi,\nabla v)$ for Lipschitz functions $u,v$. On the right, $F_p^j\to f_p$ uniformly. The uniform convergence of $F_q^j$ also gives $\nabla F_q^j\to\nabla f_q$ in the sense of distributions, and because the gradients are bounded, this holds against all functions in $L^1(\Omega)$. This gives \eqref{eq:weak} for such $\chi$. They are dense in $L^1(\Omega)$ and the Jacobians are bounded, so \eqref{eq:weak} holds in general. If $p<q$, then by Lemma~\ref{lem:order} and \eqref{eq:jac} the Jacobian of $(F_p^j,F_q^j)$ is constant and at least $0$ on each tile, and by \eqref{eq:area} the area outside the tiles tends to $0$. So
\begin{equation}\label{eq:sign}
 \det(\nabla f_p,\nabla f_q)\ge0\quad\text{almost everywhere, if }p<q .
\end{equation}

\emph{From above.} Let $b$ be continuous and independent of $j$. By \eqref{eq:jac} the double sum in Lemma~\ref{lem:mainterm} is
\[
 2\sum_{p<q}\sum_s\kappa\bigl(b_p(x_s)-b_q(x_s)\bigr)\int_{Z^j_s}\det(\nabla F^j_p,\nabla F^j_q).
\]
By \eqref{eq:diam} the diameters of the regions $Z^j_s$ are at most $\sqrt2/j$. The functions $\kappa(b_p-b_q)$ are uniformly continuous on $\Omega$. So we may replace $x_s$ by the variable of integration, and then $Z^j$ by $\Omega$, with an error that tends to $0$. With \eqref{eq:weak} and \eqref{eq:sign} we get
\begin{equation}\label{eq:limsup}
 \limsup_{j\to\infty}S^j(b)\ \le\ \frac{12}k+\int_\Omega\Psi(x,b(x))\,dx,
\end{equation}
where for $a\in\mathbb R^{k+1}$
\[
 \Psi(x,a)=\sum_{p,q}\bigl|\det(\nabla f_p(x),\nabla f_q(x))\bigr|\,\kappa(a_p-a_q).
\]

\emph{Choice of the angles.} By \eqref{eq:span} the vectors $\nabla f_p(x)$ span $\mathbb R^2$ for almost every $x$. By Lemma~\ref{lem:balance} there is $a\in[0,\pi]^{k+1}$ with $\Psi(x,a)\le0$. Let $a^1,a^2,\dots$ be a dense sequence in $[0,\pi]^{k+1}$, and let $a(x)$ be its first member with $\Psi(x,a(x))\le\gamma$. It exists because $\Psi(x,\cdot)$ is continuous, and $a(x)$ is a measurable function of $x$. The area of $\Omega$ is $\frac16$, so $\int_\Omega\Psi(x,a(x))\,dx\le\frac\gamma6$. By the theorems of Lusin and Tietze there is a continuous $b\colon\Omega\to[0,\pi]^{k+1}$ that agrees with $a$ outside a set of arbitrarily small area. As $\Psi$ is bounded, we can choose $b$ with
\[
 \int_\Omega\Psi(x,b(x))\,dx\le\gamma .
\]
For this $b$, \eqref{eq:limsup} and \eqref{eq:choice} contradict \eqref{eq:liminf}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\delta$ be the constant of Theorem~\ref{thm:wiring}. By (W) the arrangement is isomorphic to a wiring diagram with $n$ wires. The sizes of its crossings are the multiplicities of the vertices, so they are at most $\delta n$, and the two numbers $I$ agree. The number of vertices on a pseudoline is the number of crossings in which its wire takes part.
\end{proof}

\section{The constant and the Lean proof}\label{sec:remarks}
The number $\beta$ comes from one function on the circle and could be computed. The proof gives no value for $\delta$ because Section~\ref{sec:limit} argues by contradiction and passes to a subsequence.

The Lean proof takes another route at this point. It treats one wiring diagram at a time, divides the unit square into small cells and gives every class one angle in each cell. The functions $F_p$ are Lipschitz with a constant that depends only on $k$. So there is a size of cells, from a list whose length does not depend on the diagram, at which the $F_p$ are nearly affine on most cells. This statement about Lipschitz functions is still proved by compactness. The Lean proof uses compactness in two more places, as the proof here does. They are the lower bound for crossings of size at most $4$ in Lemma~\ref{lem:kernel} and the minimum in the proof of Lemma~\ref{lem:balance}. So the Lean proof gives no value for $\delta$ either. The kernel, the balanced position and the count of small crossings are the same in substance as here, with other numerical constants.

The Lean proof of Theorem~\ref{thm:main} does not use (W). For every arrangement of at least one pseudoline it constructs a further pseudoline that passes through no vertex and crosses each given one exactly once. If the given pseudolines do not all pass through one point, the orders of the vertices along them then lead to a wiring diagram with the same $I$, no crossing larger than $M$, and as many crossings on each wire as vertices on its pseudoline. No homeomorphism as in (W) is constructed. The Jordan curve theorem and the Jordan--Schoenflies theorem are used here. The version of Mathlib used does not contain them, and its own list of well-known theorems gives no proof for either. Their Lean proofs by \'Alvaro Begu\'e \cite{begue} are included in the accompanying files.

Without the bumps, that is, with $\kappa_0$ in place of $\kappa$, the same argument gives $I\ge(\frac13-o(1))n^2$ if $M/n\to0$. We do not know the supremum of the admissible $\delta$. By Corollary~\ref{cor:family} it is at most $\frac16$.

\section{Prior work}\label{sec:prior}
\emph{Straight lines.} In its dual form the question goes back to Dirac and Motzkin. They asked whether, for any $n$ points that do not all lie on one line, some point lies on at least $n/2$ of the spanned lines \cite[Section~1]{dumitrescu}. The inequality of Langer quoted in Section~\ref{sec:intro} holds over the complex numbers and is an equality for infinitely many arrangements there. De Zeeuw derives from it that some point lies on at least $(n+3)/3$ spanned lines \cite[Theorem~1.1 and Corollary~1.2]{dezeeuw}. Han had found the bound $\lceil n/3\rceil+1$ in the real plane \cite[Theorem~9]{han}. For all $n$ and without a condition on multiplicities, this contains the bound $\lceil n/3\rceil+1$ of Theorem~\ref{thm:main} for straight lines. Before that, Payne and Wood had $n^2/37$ incidences if at most $n/37$ points lie on a line \cite[Theorem~4]{payne}. Kroeker and Lund treat higher dimensions \cite[Theorem~1.3]{kroeker}. In the plane, none of these bounds has a leading term above $n^2/3$ for $I$ or above $n/3$ for one point. For straight lines too, the surplus in the leading term is what Theorem~\ref{thm:main} adds.

\emph{Pseudolines.} Langer obtains his inequality from a theorem on Euler numbers of algebraic surfaces \cite[Corollary~5.2 and Proposition~11.3.1]{langer}. De Borbon and Panov prove an inequality for simple matroids that are representable over the complex numbers \cite[Theorem~7.39]{borbon} and conjecture it for arrangements of pseudolines that do not all pass through one point \cite[Conjecture~7.42]{borbon}. In the plane, for $n\ge3$ pseudolines not all through one point with $M\le\frac23n$, the uniform vector $\frac3n(1,\dots,1)$ has coordinate sum $3$, assigns weight $3/n\le1$ to each singleton and weight $3r_v/n\le2$ to each vertex $v$, and hence lies in the matroid polytope even when $M=\frac23n$; summing the row-sum formula \cite[Remark~7.38]{borbon} for their Hirzebruch quadratic form $Q$ over all $n$ pseudolines then gives $Q(1,\dots,1)=n^2+3n-3I$, so nonpositivity on the cone again yields $I\ge n^2/3+n$. For all arrangements of pseudolines that do not pass through one point, Dumitrescu finds a pseudoline with at least $n/845$ vertices when $n$ is large \cite[Theorem~8]{dumitrescu}. His result on many pseudolines is quoted after Corollary~\ref{cor:many}.

\emph{Special cases with a surplus.} If $M\le3$, then Lemma~\ref{lem:pairs} gives $I\ge\frac12n(n-1)$. If all vertices are double points, every pseudoline has $n-1$ vertices and $I=n(n-1)$. Drawn as a wiring diagram, such an arrangement gives a finite plane graph, with the crossings as vertices and the pieces of wires between consecutive crossings as edges. Das, Rao and Sahoo characterize the degree sequences of these graphs \cite[Theorem~1]{das}. Green and Tao determine the largest number of triple points for many straight lines \cite[Theorem~1.3]{greentao}. If $M\le6$ and $n\ge9$, two known inequalities for the numbers $t_r$ of vertices of multiplicity $r$ suffice. These are $\sum_r(3-r)t_r\ge3$ of Melchior \cite{melchior}, which follows from Euler's formula, and
\[
 t_2+\tfrac32t_3\ \ge\ 8+\sum_{r\ge4}\bigl(2r-\tfrac{15}2\bigr)t_r
\]
of Shnurnikov \cite[Theorem~3]{shnurnikovpre}, \cite{shnurnikov}. Add $\frac57$ of the first and $\frac47$ of the second. For $r\le6$ the coefficients show that $I\ge\frac5{14}n(n-1)$. For $r=7$ this no longer works. In Theorem~\ref{thm:main} the multiplicities may grow in proportion to $n$.

\emph{Limits of wiring diagrams.} Wiring diagrams in which every crossing has size $2$ are also called sorting networks. Angel, Holroyd, Romik and Vir\'ag consider a uniformly random one with $n$ wires. They show that the rescaled position $2s_j/n-1$ of its $j$-th swap, for any $j$ fixed in advance, converges in distribution to a semicircle law \cite[Theorem~1]{angel}. In Section~\ref{sec:limit} the diagrams are arbitrary, and the limit along a subsequence serves only to find angles for which the sum \eqref{eq:S} is small.

We did not find a bound $I>(\frac13+\delta)n^2$ under the hypothesis $M\le\delta n$ in these works or in the searches logged. The file \texttt{sources/\allowbreak{}litsearch.md} of the Lean package lists the searches made before the paper was written, without their raw results, and says which sources could not be read in full. The README of the package lists earlier and related works with the statements compared.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Pseudoline\penalty5000{}NOver3\penalty5000{}Lower\penalty5000{}Bou} ($4897$ public declarations axiom-checked in the sealed snapshot, plus $251$ generated lemmas; $4802$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $5$ of $13$ ($38\%$) separately compared in pure-kernel Lean~4; $8$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 5/5 exact (automated check only). Witnesses (PseudolineNOver3LowerBou/axioms.out): 3 of 3 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($21$ definitions, $5$ theorem signatures), $3$ of $3$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/surplus-above-n-2-3-incidences-in-pseudoline}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:main}: Surplus of incidences & Lean Kernel & \texttt{Pseudoline\penalty1000{}NOver3\penalty1000{}Lower\penalty1000{}Bou.\allowbreak{}small\_\allowbreak{}mult} \\
Corollary~\ref{cor:family}: Families without rich vertices & Written & Not stated in Lean \\
Corollary~\ref{cor:many}: Linearly many pseudolines & Written & Not stated in Lean \\
Theorem~\ref{thm:wiring}: Surplus for wiring diagrams & Lean Kernel & \texttt{Pseudoline\penalty1000{}NOver3\penalty1000{}Lower\penalty1000{}Bou.\allowbreak{}small\_\allowbreak{}mult\_\allowbreak{}wiring} \\
Lemma~\ref{lem:finite}: Finitely many vertices & Lean Kernel & \texttt{Pseudoline\penalty1000{}NOver3\penalty1000{}Lower\penalty1000{}Bou.\allowbreak{}vertices\_\allowbreak{}finite} \\
Lemma~\ref{lem:pairs}: Pairs & Lean Kernel & \texttt{Pseudoline\penalty1000{}NOver3\penalty1000{}Lower\penalty1000{}Bou.\allowbreak{}sum\_\allowbreak{}mult\_\allowbreak{}mul\_\allowbreak{}pred} \\
Lemma~\ref{lem:rows}: Incidences along pseudolines & Lean Kernel & \texttt{Pseudoline\penalty1000{}NOver3\penalty1000{}Lower\penalty1000{}Bou.\allowbreak{}incidences\_\allowbreak{}eq\_\allowbreak{}sum\_\allowbreak{}verts\penalty1000{}On} \\
Lemma~\ref{lem:kernel}: Kernel & Written & Lean proves a variant with other constants \\
Lemma~\ref{lem:balance}: Balanced position & Written & Lean proves the balanced position \\
Lemma~\ref{lem:order}: Order of the classes & Written & Used only in the written proof \\
Lemma~\ref{lem:potential}: Potentials of the classes & Written & Used only in the written proof \\
Lemma~\ref{lem:below}: Estimate from below & Written & Lean proves a variant with other constants \\
Lemma~\ref{lem:mainterm}: Main term & Written & Lean proves a variant with other constants \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Data availability and use of AI}\label{sec:data}
This paper's public repository is published together with the paper. It contains the Lean package with the formal statements and their proofs. Beside the package, in the folder \texttt{paper}, it contains the short script \texttt{compute.py}. The script recomputes the example of Figure~\ref{fig:hero} and checks some of the identities and constants in the text, partly for finitely many cases only. The file \texttt{Verify.lean} prints the axioms of theorems and of one definition, \texttt{Arc\penalty5000{}Data.\allowbreak{}local\penalty5000{}Sequences}. No step of the proof depends on a computation. AI systems assisted in developing and checking the mathematics and in preparing this paper. No human mathematician has yet refereed the proof.


\begin{thebibliography}{99}
\bibitem{angel} Omer Angel, Alexander E. Holroyd, Dan Romik, B\'alint Vir\'ag. \emph{Random sorting networks}. Advances in Mathematics 215 (2007), 839--868. \href{https://arxiv.org/abs/math/0609538}{arXiv:math/0609538}.
\bibitem{begue} \'Alvaro Begu\'e. \emph{The Jordan--Sch\"onflies theorem in Lean}. Lean library schoenflies-lean (2026), commit 05a43d2. \url{https://github.com/alonamaloh/schoenflies-lean}.
\bibitem{borbon} Martin de Borbon, Dmitri Panov. \emph{A Miyaoka--Yau inequality for hyperplane arrangements in \(\mathbb{CP}^n\)}. Journal of the London Mathematical Society 113(4) (2026), e70525. doi:\href{https://doi.org/10.1112/jlms.70525}{\nolinkurl{10.1112/jlms.70525}}. The numbers of the statements are those of \href{https://arxiv.org/abs/2411.09573}{arXiv:2411.09573}, version 3.
\bibitem{deborbonpoint} Martin de Borbon. \emph{Point-balanced arrangements in the real projective plane and the Hirzebruch property}. \href{https://arxiv.org/abs/2610.09826}{arXiv:2610.09826} (2026).
\bibitem{das} Sandip Das, Siddani Bhaskara Rao, Uma kant Sahoo. \emph{Pseudoline arrangement graphs: degree sequences and eccentricities}. \href{https://arxiv.org/abs/2103.02283}{arXiv:2103.02283} (2021).
\bibitem{dumitrescu} Adrian Dumitrescu. \emph{The Dirac--Goodman--Pollack conjecture}. Discrete \& Computational Geometry 72 (2024), 728--742. doi:\href{https://doi.org/10.1007/s00454-023-00487-z}{\nolinkurl{10.1007/s00454-023-00487-z}}. The copy read is \href{https://arxiv.org/abs/2204.06101}{arXiv:2204.06101}, version 3.
\bibitem{felsner} Stefan Felsner, Jacob E. Goodman. \emph{Pseudoline arrangements}. In: Handbook of Discrete and Computational Geometry, 3rd edition, CRC Press (2017), Chapter 5. \url{https://www.csun.edu/~ctoth/Handbook/chap5.pdf}. The theorem used is attributed there to J. E. Goodman, \emph{Proof of a conjecture of Burr, Gr\"unbaum, and Sloane}, Discrete Mathematics 32 (1980), 27--35.
\bibitem{greentao} Ben Green, Terence Tao. \emph{On sets defining few ordinary lines}. Discrete \& Computational Geometry 50 (2013), 409--468. \href{https://arxiv.org/abs/1208.4714}{arXiv:1208.4714}.
\bibitem{han} Zeye Han. \emph{A Note on the Weak Dirac Conjecture}. Electronic Journal of Combinatorics 24(1) (2017), P1.63. \href{https://arxiv.org/abs/1701.06266}{arXiv:1701.06266}.
\bibitem{kroeker} Matthew E. Kroeker, Ben Lund. \emph{Ordinary lines, point degrees, and matroid density}. \href{https://arxiv.org/abs/2610.21415}{arXiv:2610.21415} (2026).
\bibitem{langer} Adrian Langer. \emph{Logarithmic orbifold Euler numbers of surfaces with applications}. Proceedings of the London Mathematical Society 86 (2003), 358--396. \href{https://arxiv.org/abs/math/0012180}{arXiv:math/0012180}.
\bibitem{lps} Ben D. Lund, George B. Purdy, Justin W. Smith. \emph{A pseudoline counterexample to the strong Dirac conjecture}. Electronic Journal of Combinatorics 21(2) (2014), P2.31. \href{https://arxiv.org/abs/1202.3110}{arXiv:1202.3110}.
\bibitem{melchior} E. Melchior. \emph{\"Uber Vielseite der projektiven Ebene}. Deutsche Mathematik 5 (1941), 461--475. We read only the two reviews.
\bibitem{payne} Michael S. Payne, David R. Wood. \emph{Progress on Dirac's conjecture}. Electronic Journal of Combinatorics 21(2) (2014), P2.12. \href{https://arxiv.org/abs/1207.3594}{arXiv:1207.3594}.
\bibitem{bohne} J\"urgen Richter-Gebert, G\"unter M. Ziegler. \emph{Zonotopal tilings and the Bohne--Dress theorem}. In: Jerusalem Combinatorics '93, Contemporary Mathematics 178 (1994), 211--232. \url{https://science-to-touch.com/Articles/jrg/13_BohneDress.pdf}.
\bibitem{shnurnikov} Igor N. Shnurnikov. \emph{A \(t_k\) inequality for arrangements of pseudolines}. Discrete \& Computational Geometry 55 (2016), 284--295. doi:\href{https://doi.org/10.1007/s00454-015-9744-4}{\nolinkurl{10.1007/s00454-015-9744-4}}.
\bibitem{shnurnikovpre} Igor N. Shnurnikov. \emph{On the number of regions and multiplicities of vertices in plane arrangements}. \href{https://arxiv.org/abs/1203.1296}{arXiv:1203.1296} (2012), in Russian.
\bibitem{dezeeuw} Frank de Zeeuw. \emph{Spanned lines and Langer's inequality}. \href{https://arxiv.org/abs/1802.08015}{arXiv:1802.08015} (2018).
\end{thebibliography}
\end{document}